\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\leg}[1]{\left(\frac{#1}p\right)}
\usepackage{booktabs}
\allowdisplaybreaks[1]
\newcommand{\RR}{\mathcal R}
\title[Binomial transforms on residue discs]{Binomial transforms of Delannoy polynomials on residue discs and a cubic trace}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Binomial transforms of Delannoy polynomials on residue discs and a cubic trace},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We give the affine reduction modulo the square of an odd prime of a two-parameter binomial transform on every residue disc. On the disc of negative two thirds at primes congruent to one modulo three a cubic Jacobi sum shows that the normalized transform is a bijective isometry. It has a unique simple zero in that disc. The calculation, together with a cubic character sum, gives the two evaluations in Z.-W. Sun's Conjecture~6.5.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
The two sums of Z.-W. Sun \cite[Conjecture~6.5, p.~28]{sun} involve the Delannoy polynomials at the parameters $-2/3$ and $-1/6$. Their first digits are governed by a finite binomial convolution. In one residue class the first digit vanishes identically, and the question asks for the next one. We calculate that digit as a function of the lift of the parameter.

Use the falling-product definition of $\binom{x}k$ with $\binom{x}0=1$. Put
\[
 d_k(x;u)=\sum_{j=0}^k\binom kj\binom xj u^j,\qquad
 L_N(x)=\sum_{k=0}^{N-1}\binom xk d_k(x;2).
\]
Guo and Guo \cite{Guo} study related sums of squares of $d_k$. Here the weight is linear in $d_k$, and we vary both its argument and the base. We study the polynomials
\[
 \RR_N(x,v)=\sum_{k=0}^{N-1}(-1)^k\binom xk d_k(-1-x;v)
 \qquad (N\ge1).
\]
In particular $\RR_N(x,2)=L_N(x)$ by Lemma~\ref{reverse}. Let $p$ be an odd prime and write $\leg{u}$ for the Legendre symbol. We include the classical sextic binomial evaluation to specify the sign. Our focus is the dependence on the lift and the cancellation of two exceptional contributions.
\subsection*{Main results}
\begin{introtheorem}[Two parameters]\label{A}
For any odd prime $p$, $0\le a<p$, $x=a+pt$ and $t,v\in\Zp$, write $b=p-1-a$. Then
\[
 \RR_p(x,v)\equiv v^a\binom{x+a}a+
 pt\sum_{\substack{0\le j\le b\\j\ne a}}
             \binom bj\frac{(-v)^j}{a-j}\pmod{p^2}.
\]
\end{introtheorem}
The argument in \S\ref{disc} applies without a nonvanishing hypothesis on either parameter.
\begin{introtheorem}[A complete disc]\label{B}
Let $p=3m+1$ be prime, $p>3$, and let $u=2^{-m}/\binom{2m}m$. For every $t\in\Zp$,
\[
 L_p(2m+pt)/p\equiv-\frac32\{2u+(1+3u)t\}\pmod p .
\]
The slope factor $1+3u$ is always a unit. The map $t\mapsto L_p(2m+pt)/p$ is a bijective isometry of $\Zp$, and $L_p$ has a unique simple zero on $2m+p\Zp$.
\end{introtheorem}
See \S\ref{lift}. The same lifting criterion works on any disc where the constant term vanishes modulo $p$ and the reduced slope is nonzero.
\begin{introcorollary}[Sun's two evaluations]\label{C}
For every prime $p>3$ one has
\[
 L_p(-2/3)\equiv\begin{cases}
 p\pmod{p^2}&p\equiv1\pmod3,\\
 -\dfrac13\binom{(p+1)/2}{(p+1)/6}\pmod p&p\equiv2\pmod3 .
 \end{cases}
\]
If $p\equiv1\pmod3$ take $p=X^2+3Y^2$ with $X\equiv1\pmod3$. Then
\[
 L_p(-1/6)\equiv
 \begin{cases} 2X\leg{-2}&p\equiv1\pmod3,\\ 0&p\equiv2\pmod3\end{cases}
 \pmod p .
\]
\end{introcorollary}
The representation and the normalization are justified in \S\ref{finish}.

\section{Proof strategy and dependencies}
A finite reversal gives a product with one factor removed. We must isolate the term in which that factor is divisible by $p$ before division.
\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},box/.style={rounded corners=2pt,draw,inner sep=4pt,text width=36mm},main/.style={box,thick,fill=black!6},arr/.style={-{Stealth[length=2mm]}}]
\node[box] (r) at (0,0) {Finite reversal\\Lemma~\ref{reverse}};
\node[box] (d) at (5,0) {First digit\\Lemma~\ref{first}};
\node[main] (a) at (0,-1.6) {Theorem~\ref{A}\\Exceptional term};
\node[box] (b) at (-4.8,-1.6) {Integral and trace\\Lemmas~\ref{finite}, \ref{nonzero}};
\node[box] (c) at (5,-1.6) {Cubic trace\\Lemma~\ref{trace}};
\node[main] (y) at (-2.4,-3.2) {Theorem~\ref{B}\\Disc and lifting};
\node[main] (z) at (2.4,-4.8) {Corollary~\ref{C}\\\cite[Conj.~6.5]{sun}};
\foreach \x/\y in {r/a,a/y,b/y,y/z,c/z}\draw[arr] (\x)--(\y);
\draw[arr] (d.east)--++(.33,0)|-(z.east);
\end{tikzpicture}
\end{center}
Thin boxes give auxiliary results. Thick boxes give the main statements. The citation identifies the question.
\section{Reversal and the exceptional term}\label{disc}
\begin{lemma}\label{reverse}
For $N\ge1$ one has $\RR_N(x,2)=L_N(x)$. For general $v$,
\[
 \RR_N(x,v)=(-1)^{N-1}\sum_{j<N}v^j\binom{-1-x}j
 \binom xj\binom{x-j-1}{N-1-j}.
\]
\end{lemma}
\begin{proof}
Summing $\sum_{k\ge j}\binom kj z^k=z^j/(1-z)^{j+1}$ gives
$\sum_{k\ge0}d_k(x;2)z^k=(1+z)^x/(1-z)^{x+1}$.
Replacing $(x,z)$ by $(-1-x,-z)$ preserves this series. For the general identity interchange $k,j$ and use
$\binom xk\binom kj=\binom xj\binom{x-j}{k-j}$. Pascal's identity telescopes the alternating partial sum up to $N-1-j$, giving the displayed sign.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{A}]
For $j\ne a$ the last two factors with top parameters $x$ and $x-j-1$ have product
\[
 \frac{\prod_{0\le i<p,\,i\ne j}(x-i)}{j!(p-1-j)!}
 =\frac{p\binom xp\binom{p-1}j}{x-j}.
\]
Removing $x-a=pt$ gives $\binom xp\equiv t\bmod p$, because the remaining factors represent the nonzero residues once. Thus $\binom{p-1}j\equiv(-1)^j$ and $\binom{-1-x}j\equiv\binom bj$ give the sum in the theorem. At $j=a$ the product without division is
\[
 (-1)^b\prod_{i=1}^a(1+pt/i)\prod_{i=1}^b(1-pt/i)
 \equiv(-1)^a\{1+pt(H_a-H_b)\}\pmod{p^2},
\]
where $H_n=\sum_{i=1}^n1/i$. The difference vanishes modulo $p$ by pairing $i$ with $p-i$ in $H_{p-1}$. Multiplication by $\binom{-1-x}a=(-1)^a\binom{x+a}a$ proves the claim, including $t=0$.
\end{proof}
\begin{lemma}\label{first}
For $0\le a<p$, $x\equiv a\bmod p$, one has
$L_p(x)\equiv2^a\binom{2a}a\bmod p$. The residue vanishes exactly when $2a\ge p$.
\end{lemma}
\begin{proof}
Reduce the polynomial at $a$. Exchanging sums gives
$\sum_{j=0}^a2^j\binom aj^2 2^{a-j}$ by the binomial theorem. Extract degree $a$ from $(1+z)^a(1+z)^a$ and use the valuations of the factorials.
\end{proof}

\section{The lift at two thirds}\label{lift}
For $p=3m+1>3$ the integer $m$ is even. Set $C=\binom{2m}m$.
\begin{lemma}\label{finite}
In $\Fp$ one has
\[
 I=\sum_{j=0}^m\frac{(-2)^j\binom mj}{m+1+j}
 =\frac32(1+2^{-m}/C).
\]
\end{lemma}
\begin{proof}
Multiplication by $2^{m+1}$ gives the integral of $y^m(1-y)^m$ over $[0,2]$. The interval $[0,1]$ gives $1/((2m+1)C)$ by $m$ integrations by parts. On $[1,2]$ use $y=1+z$ and evenness of $m$ to obtain
$D=\sum_{j=0}^m\binom mj/(m+1+j)$. All denominators are units. Reversing $j$ gives $D\equiv-\sum_j\binom mj/(m+j)$. With the outside binomials defined to be zero, addition gives
\[
 2D\equiv\sum_{j=-1}^{m}\frac{\binom mj-\binom m{j+1}}{m+1+j}
 =\sum_{j=-1}^{m}\frac{(2j+1-m)\binom{m+1}{j+1}}{(m+1)(m+1+j)}
 \equiv\frac{2^{m+2}}{m+1}.
\]
Indeed $2j+1-m-2(m+1+j)=-p$. Thus $D\equiv3\cdot 2^m$, and the first integral is $3/C$ modulo $p$. Division by $2^{m+1}$ proves the lemma.
\end{proof}
\begin{lemma}[Nonvanishing of the slope]\label{nonzero}
For every prime $p=3m+1$ the element $1+3\cdot 2^{-m}/C$ is a unit.
\end{lemma}
\begin{proof}
We include the trace calculation to fix the normalization of the classical binomial congruence \cite[(9.1)]{HW}. Choose a reduction of the Eisenstein integers into $\Fp$, sending $\zeta_3$ to a fixed primitive cube root of unity in $\Fp$. Let $\psi$ be the cubic character reducing to $x^m$, extended by zero. Put $J=\sum_{x\in\Fp}\psi(x(1-x))$.
In $J\overline J$ write $x=uv$ with $v\ne0,1$. At $u=1$ the inner sum is $p-2$. At $u\ne0,1$ the map $v\mapsto(1-uv)/(1-v)$ takes all values except $1,u$ once, giving inner sum $-1-\psi(u)$. As $\sum\psi=\sum\psi^2=0$, the weighted sum is $p$. On $\Fp\setminus\{0,1\}$ the order-three permutation $x\mapsto1/(1-x)$ preserves each summand since the quotient of the arguments is $-1/(1-x)^3$. Its two fixed points satisfy $x(1-x)=1$. Thus $J\equiv2\pmod{3\mathbb Z[\zeta_3]}$, so
\[
  2J=r+3s\sqrt{-3},\qquad r\equiv1\pmod3,\qquad 4p=r^2+27s^2
\]
with $r,s\in\mathbb Z$. Reducing $J$ and $\overline J$ amounts to summing $(x(1-x))^m$ and $(x(1-x))^{2m}$. Only the second has a positive degree divisible by $p-1$, with coefficient $C$ in degree $3m$. Thus $r\equiv-C\bmod p$.

A zero slope would imply $r\equiv3\cdot 2^{-m}$, hence $p\mid(r-3)(r^2+3r+9)$. For $p\ge13$, $|r|\le2\sqrt p$ gives $|r-3|<p$ and $0<r^2+3r+9<7p$. We cannot have $r=3$. The quotient $(r^2+3r+9)/p$, if integral, is $1$ modulo three and hence $1$ or $4$. In the first case $(r+2)^2+8=9s^2$, impossible modulo three since $r\equiv1$. In the second case $3r+9=27s^2$, equally impossible. At $p=7$ the slope factor is $2$ modulo seven.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{B}]
Put $a=2m$. Since $a-j\equiv-(m+1+j)$, the nonexceptional contribution divided by $p$ is $-tI$. The other term uses
\[
 \binom{x+2m}{2m}=\binom{m-p(1+t)}{2m}
 \equiv\frac{p(1+t)}{m C}\pmod{p^2}.
\]
In fact the zero factor at $m$ is $-p(1+t)$ and the complementary product is $(-1)^{m-1}m!(m-1)!$. As $2^{2m}\equiv2^{-m}$ and $1/m\equiv-3$, addition gives the stated affine formula.

The polynomial $L_p$ has integral $p$-adic coefficients, since its denominators divide products of factorials of indices below $p$. Thus $L_p(2m+pt)/p$ has integral coefficients and every coefficient of degree at least two belongs to $p\Zp$. By Lemma~\ref{nonzero} the slope is a unit, so the difference at $s,t$ is $(s-t)$ times a unit by factoring each monomial difference. To solve for any target choose the unique residue modulo $p$, then add $p^r j$ at precision $r+1$. Modulo $p^{r+1}$ the value changes by the slope times $p^rj$, giving one possible digit $0\le j<p$. Completeness gives the asserted bijection. The derivative of the normalized map is the same unit modulo $p$ everywhere and equals $L_p'(2m+pt)$. Thus the zero above $t\equiv-2u/(1+3u)\bmod p$ is simple.
\end{proof}
\section{The trace and the two specializations}\label{finish}
\begin{lemma}\label{trace}
For $p=6b+1$ prime, $\binom{3b}b\equiv2X\bmod p$ for the representation in Corollary~\ref{C}.
\end{lemma}
\begin{proof}
Write $\chi$ for the quadratic character and $\psi$ for a cubic character, both zero at zero. Let $A=-\sum_{s\in\Fp}\chi(1+s^3)$. Expanding $(1+s^3)^{3b}$ modulo $p$ and summing leaves just degree $p-1$ among positive multiples of $p-1$, hence $A\equiv\binom{3b}b$. Counting preimages of $-s^3$ gives $A=-J-\bar J$ for
$J=\sum_t\psi(t)\chi(1-t)$ in the Eisenstein integers. Here $-1$ is a cube. In $J\bar J$ put $t=uv$ for $v\ne0$. The inner sum
$\sum_{v\ne0}\chi((1-uv)(1-v))$ is $p-2$ when $u=1$ and $-1-\chi(u)$ when $u\ne0,1$. Indeed, complete the square and use $\sum_z\chi(z^2-d)=-1$ for $d\ne0$, obtained by counting $(z-w)(z+w)=d$. The sums of $\psi$ and $\psi\chi$ vanish, giving $J\bar J=p$.

There are three zero summands and $p-3$ signs, so $A$ is even. Grouping $s\ne0$ in triples gives $A\equiv-1\bmod3$. Consequently $-J=X+Y\sqrt{-3}$ with $X,Y$ integers, since the trace is even, and $2X=A$ fixes $X\equiv1\bmod3$. This suffices for every representation. Indeed the Eisenstein lattice has covering radius less than one (round both coordinates in the basis $1,\zeta_3$), hence its norm is Euclidean. Every factor of norm $p$ is therefore associated to $J$ or its conjugate. Of the six units only the real signs preserve integral coordinates here, since $X,Y$ have opposite parity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{C}]
For $p=6b+1$, $-2/3=2m-2p/3$ with $m=2b$. The coefficient of $u$ disappears at $t=-2/3$, giving the first congruence. The least residue of $-1/6$ is $b$. Lemma~\ref{first} gives
\[
 L_p(-1/6)\equiv2^b\binom{2b}b
 \equiv2^b(-4)^b\binom{3b}b\equiv\leg{-2}2X\pmod p ,
\]
using $\binom{2b}b=(-4)^b\binom{-1/2}b$, Euler's criterion and Lemma~\ref{trace}.

For $p=6b-1$, the least residue of $-1/6$ is $(5p-1)/6>(p-1)/2$. For $-2/3$ the residue is $a=2b-1$. Reflecting the top parameter gives
\[
 \binom{2a}a\equiv-\binom{4b-1}{2b-1}=-\tfrac12\binom{4b}{2b},
\quad
 \binom{4b}{2b}=4^{2b}\binom{2b-1/2}{2b}
 \equiv\frac{4^{2b}}3\binom{3b}b\pmod p.
\]
Indeed $2b-1/2\equiv-b$ and $\binom{-b}{2b}=\binom{3b-1}{2b}$. Lemma~\ref{first} and $2^{6b-2}\equiv1$ finish the proof.
\end{proof}

\section{Examples and reproducibility}
At $p=7$ we have $m=2$, $u\equiv5$ and $1+3u\equiv2$. The reduced map is $6+4t$ modulo seven, with its zero at $t=2$ and value one at $t=-2/3$. At $p=5$ the two first digits are $-1$ and $0$. For the zero $\alpha$ in Theorem~\ref{B} the isometry gives $v_p(L_p(x))=v_p(x-\alpha)$ throughout the disc.

\subsection*{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The accompanying \texttt{disc83.py} checks the full first-order polynomial at a grid of lifts and weights by the defining double sums. For a longer check \texttt{dualcheck83.cu} uses the recurrence
\[
(k+1)d_{k+1}(x;2)=(2x+1)d_k(x;2)+k d_{k-1}(x;2),
\]
obtained by logarithmic differentiation of the generating series, with $d_{-1}=0,d_0=1$. Run \texttt{python -B dualcheck83.py} for the CPU control. The CUDA run on a GeForce RTX 3050 covered the 5,131 primes from $5$ to $49,999$. The two entries were also computed directly through $251$. These tests have no role in the proof.

\subsection*{Provenance statement}
ChatGPT and Codex assisted with the derivations, numerical tests, literature search and writing. Human review is pending. No formal verification or claim of chronological priority is made.

\end{document}